\documentclass[11pt,letterpaper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hmargin=1.02in,top=.98in,bottom=.95in,headheight=16pt,headsep=18pt,footskip=31pt]{geometry}
\usepackage{xcolor,fancyhdr,enumitem,array}
\usepackage[unicode,colorlinks=true,pdfencoding=auto,bookmarksnumbered=true]{hyperref}
\definecolor{ink}{HTML}{162F42}
\definecolor{green}{HTML}{00625A}
\definecolor{slate}{HTML}{495F70}
\hypersetup{urlcolor=green,linkcolor=green,citecolor=green,
pdftitle={Arithmeticity of Calabi--Yau attractors and Moore's weak conjecture},
pdfauthor={Christopher D. Long},
pdfsubject={Rank-two descent and arithmeticity}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\DeclareMathOperator{\Lie}{Lie}

\DeclareMathOperator{\End}{End}

\numberwithin{equation}{section}
\setlist{leftmargin=1.7em,topsep=.3em,itemsep=.35em,parsep=0pt}
\newcommand{\kb}{\overline{\Q}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\sz}{\operatorname{size}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Act}{\mathcal F}
\newcommand{\Hd}{\mathrm{dR}}

\title{\vspace{-1.6em}\bfseries\color{ink}Arithmeticity of Calabi--Yau attractors\\[3pt]and Moore's weak conjecture}
\author{\href{https://orcid.org/0009-0002-7614-381X}{Christopher D. Long}}
\date{29 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that a smooth projective polarized Calabi--Yau threefold attractor has a number-field model exactly when its extreme Hodge plane is rational. This gives the weak form of Moore's arithmeticity conjecture, including a single embedding for a fixed polarized moduli problem. The proof uses the arithmetic return, flag comparison and orbit estimates of OpenAI. For descent we specialize the method of Zhang and Yang to the trace of the extreme projector and use a differential argument on the fixed part. For the converse we apply a rational-line comparison to an exterior power and test one tensor involving the conjugate variety. The equivalence extends to odd dimensions at least three for varieties with trivial canonical bundle and vanishing irregularity. No monodromy restriction is required.
\end{abstract}

\section{The arithmetic question}

Let $X$ be a connected smooth projective complex $n$-fold with
$K_X\simeq\mathcal O_X$ and $h^{1,0}=0$, and let $H$ be an ample line bundle. Put
\[
 V=H^n(X,\Q),\qquad L_X=H^{n,0}\oplus H^{0,n},\qquad
 r(X)=\dim_\Q(V\cap L_X).
\]
An attractor in the cohomological sense has $r(X)>0$. A rational charge can be multiplied by a nonzero integer to give an integral one. For $n=3$ these are the threefolds of \cite{I}, since Serre duality gives $h^{2,0}=0$. Write $k=\kb\subset\C$.

\begin{theorem}\label{main}
For $n\ge2$, if $r(X)=2$, the pair $(X,H)$ has a model over a number field. For odd $n\ge3$ the following equivalence holds among attractors:
\[
 (X,H)\text{ has a number-field model}\quad\Longleftrightarrow\quad r(X)=2 .
\]
For each fixed polarized moduli problem of fixed Hilbert polynomial there is one locally closed embedding of coarse moduli into projective space over $k$ in which every rank-two point is algebraic.
\end{theorem}

In dimension three the positive direction and the embedding give the weak form of \cite[Conjecture 8.2.2 and Remark 3 of \S8.2]{Mo}. The field may depend on the point. We make no assertion of a common field for all basins of a marked charge. Rationality of the plane leaves the slope of the holomorphic line undetermined, so the special-coordinate question in \cite[Conjecture 8.2.1]{Mo} is separate.

\begin{theorem}\label{param}
Let $\pi$ be a smooth projective family of $n$-folds over a smooth $k$-variety $S$, with $n\ge2$ and $h^{n,0}=1$. At a complex point $x$ suppose the differential of the top period line is injective and the extreme plane is rational. Then $x\in S(k)$.
\end{theorem}

\paragraph{Antecedents.}
Moore credits Nori with the implication from the Hodge conjecture \cite[\S3.6.3, item 2]{Lect}. For examples and the splitting see \cite{C}. Lam treats variations of Gross type \cite[Theorem 1.0.3]{Lam}. Lam and Tripathy obtain conditional counterexamples to general arithmeticity in higher odd dimensions \cite{LT}. The distinction between one and two charges is essential.

The threefold statements were given under comparison hypotheses in \cite[Theorem 3.1 and Corollary 5.1]{I}. Section 5 of that paper also gives a conditional reduction to isolated Hodge loci. Zhang and Yang \cite[Theorem 3.1]{ZY} prove a more general Hodge-locus assertion under their (A1)--(A2). We follow their arithmetic argument, including the limiting kernel, and verify the needed inputs directly against \cite{M}. Goel \cite{Go} states broader absolute Hodge results. We do not invoke those results or claim priority for the Hodge-locus method.

\paragraph{Inputs and organization.}
Our deep inputs are the written preprint \cite[\S\S4--6]{M}, which uses \cite{A}, and classical geometric results. We take the stated theorems of these recent preprints as external results. The argument does not assume the Hodge or absolute Hodge conjecture or any of the four comparison hypotheses of \cite{I}. In particular the orbit bound of \cite{M} by itself would not identify a Mumford--Tate group. We use the stable-line argument of \cite[\S15.2]{Z} in the pure point case, giving the details with the markers of \cite{M}. This avoids any need for a general identification of the two groups or for a relative period theorem as in \cite{LL}. We use no formal verification of this application.

\section{The comparison used in the proof}\label{inputs}

We record the rules precisely enough to make the quantifiers and the arithmetic transports explicit. All logarithms are natural except where indicated. Write $K\to\infty$ for the measurement scale, denoted by $k$ in \cite{M}, and call $K^{o(1)}$ bounds subpower. Pass to a nonprincipal ultrafilter on a chosen subsequence for limiting sizes. A rational space has low height if it has a basis whose numerators and denominators are subpower in the fixed lattice basis.

\subsection{Data and packets}
Work on a smooth irreducible affine variety $W/k$ with a complex point $w$ generic over $k$. A point base is allowed. We use pure systems built from smooth projective cohomology by sums, tensor operations and Tate twists. These are compatibly presented in the sense of \cite[\S8.1]{M}. We use the free Betti lattices in local markings, their completed arithmetic realizations by smooth proper comparison, and the algebraic de Rham bundles with connection. Cup product, duality and alternating tensors are compatible in the three realizations. For integral exterior powers use the free exterior lattice in the rational alternating summand, without dividing in a finite ring.

Let $c$ denote Betti-to-de Rham comparison. For a finite collection of systems $U$ choose algebraic descending exhaustive separated filtrations $\Act$ with
$\nabla\Act^p\subset\Act^{p-1}\otimes\Omega^1$. Call $F=c^{-1}\Act$ the active flag and $G$ the ordinary Hodge flag in the marking. Only $\Act$ on the de Rham side is needed. There is a fixed spreading as in \cite[Theorem 5.5]{M}, allowing shrinking, a finite \'etale lift and a fixed number field $E$ containing $i$. Make this choice before taking arithmetic images.

At an algebraic point $b$ of this spread use boundedly many packets of embeddings of a common field of definition extending the fixed embedding of $E$. All images of $b$ in the packets must tend uniformly to the chosen lift of $w$. Write $\delta$ for the least packet mass, measured among \emph{all} embeddings. Require
\begin{equation}\label{budget}
  1+h(b)+\log K\le\delta K^\alpha,\qquad 0<\alpha<1,\qquad
  \max\{7/10,(1+\alpha)/2\}<\beta_-<\beta_+<1 .
\end{equation}
Here $h$ is absolute logarithmic affine height. Take all lifts on adjoining extra finite measurement data. This does not change masses.

\subsection{Finite measurements}
We recall \cite[\S5.1, Theorems 5.2 and 5.5]{M}. A band $[a,b']$ consists of successive binary label digits at positions $j\log 2/\log K$, with consistent rounding at cuts. For $m$ digits the wire group is two copies of $\Lambda/2^m\Lambda$ for the Betti lattice $\Lambda$. Labels belong to the dual group. The low $l$ label digits correspond to the wire subgroup of multiples of $2^{m-l}$, the high digits to its quotient. Matrices on the wires act by ordinary reduction on each grade.

The flag state $X=L(U,F;G)$ on a band has a limiting size. Only the following properties of the ordered states are used.
\begin{enumerate}
\item On a wide fixed band $[-R,R]$, for pure weight $d$ and dimension $r$,
\begin{equation}\label{formula}
 \sz X=(2R-d)r+2\eta h(F)+2(1-\eta)h(G),\qquad
 h(D)=\sum_p p\dim\Gr_D^p .
\end{equation}
The active length $\eta\in[\eta_0,1]$ may depend on the grid, with $\eta_0>0$ depending only on $\beta_+$. At any fixed ranges, perturbing the flags by $\exp(-\omega(K))$ does not change the state. Here this denotes decay faster than every $\exp(-CK)$.
\item Subgroup and quotient residues preserve order and split size additively. The pushforward $f_!$ along a surjection is the quotient residue. For any map it is obtained by a product with a cold target followed by the quotient along $[f,1]$. Pushforwards compose. A map is an arrow from $X$ to $Y$ exactly if $f_!X\le Y$, tested by equality of the sizes of $Y\vee f_!X$ and $Y$. Arrows add, subtract and induce arrows on compatible grades. An injective pushforward preserves size. On two copies of a single coordinate the cold and hot states have sizes zero and twice the band width.
\item Integral maps of subpower size preserving weights and both flags give arrows. On a wide band a low-height rational subspace gives the states for the induced flags on subgroup and quotient provided there are adapted frames as in \cite[Theorem 5.2(4)]{M}. We use only pure weights, so the change to moving coordinates is scalar. A uniformly conditioned frame for each flag separately adapted also to the subspace suffices. The lattice conventions are saturated intersection and free quotient.
\item On one coordinate of weight $d$ with both flags jumping at zero the state is the shifted marker. It reads label digits below $d/2$ as cold and above $d/2$ as hot, in product form up to vanishing distance. One threshold digit is immaterial.
\end{enumerate}

The comparison theorem selects one embedding per packet, thermal data and grids and a common sequence of exponents tending to a generic point of $(\beta_-,\beta_+)$. For a prescribed finite list of measurements the limiting sizes agree across packets. These are finite positive primitive operations, including products, anchors, subgroup and quotient residues, pushforwards, joins and gradings. They allow identifications on finite subquotients. The instructions must be transported through the arithmetic fibres on both copies. The bands and maps can vary with $K$, with endpoints and operation counts uniformly bounded. In particular every test below is prescribed \emph{before} selection, and simultaneous equality is used only within a single application.

\subsection{Returns and actual orbit spans}
In the moving case prescribe a regular function $f$ with $f(w)$ transcendental, included among the affine coordinates. By \cite[\S4, especially Lemma 4.2]{M} take a sequence of smooth geometrically irreducible moving varieties $Z_K$ over number fields $E_K$ mapping to the fixed spreading. On the distinguished fine sheet the maps approach the lifted centre within $\exp(-\omega(K))$ and $f$ is submersive. Use the lifted component after the fixed spreading, with the common local marking of the two sheets there. For every connected finite \'etale cover of degree $D$ over $E_K$ one closed point gives packets for all lifts of the fine sheet, with image $b$ on the fixed spread satisfying
\begin{equation}\label{returns}
        (1+h(b)+\log K)/\delta\le D K^{\alpha_0}
\end{equation}
for a fixed suitable $\alpha_0<1$. At a point base take the same point throughout. A degree $D$ orbit of finite data gives packets of mass $1/(D[E:\Q])$ by orbit--stabilizer, so \eqref{returns} holds for any fixed $0<\alpha_0<1$ eventually.

Let $\Gamma$ be the arithmetic fundamental group image of $Z_K$ over $E_K$, or the Galois image at a point. For an integral row $e$ on $U$ put
\[
  M_2=\langle eg:g\in\Gamma\rangle_{\Z_2},\quad
  q=\operatorname{rank}_{\Z_2} M_2,\quad I=[M_2^{\mathrm{sat}}:M_2].
\]
Include in the initial spreading the Hodge comparison on $U$ twisted to have nonnegative indices. This is the required twisted dual for the row system. By \cite[Theorem 6.1]{M}, for a fixed row, the span of $M_2$ over $\Q_2$ has a rational form of low height and $I$ is subpower. The theorem uses the coarse sheet internally. Let $B$ be the rational annihilator and set $Q=U/B$ in Betti coordinates. By minors in fixed dimension $B$ has low height. Saturated bases and integral quotient lifts can be taken of subpower size by fixed-dimensional Hermite reduction. The completed kernel is stable, and the completed dual quotient lattice is $M_2^{\mathrm{sat}}$. No Hodge structure on $B$ is implicit.

\begin{lemma}[Row comparison]\label{row}
Suppose $e\ne0$, $U$ has weight zero, and at the centre $e$ kills $F^1$ and $G^{a+1}$ for an integer $a\ge0$. After passing to a subsequence of constant $q$, let $X_Q$ be the full-band quotient residue at the selected reference embedding. Then
\[
                          \sz X_Q\le(2R+2a)q .
\]
\end{lemma}
\begin{proof}
Choose $\epsilon>0$ with $\alpha_0+\epsilon r^2<\alpha<1$ for $r=\dim U$. Mark a basis modulo $2^j$, $j=\lfloor\epsilon\log_2 K\rfloor$. Its orbit cover is connected over the ground field and has degree at most $2^{jr^2}$, giving \eqref{budget} by \eqref{returns}. Choose $q$ orbit rows $e_i=eg_i$ forming a basis of $M_2$ by reduction in $M_2/2M_2$ and lifting. Use packets for the reference and the $g_i$ changes of marking. Merge coincident packets.

Take the quotient on the entire band, then subdivide into boundedly many bands $J$ of at most $j$ digits. The tests are the sizes of all the images of the resulting grades by the $e_i$ reduced to the respective lengths. In the reference fibre choose a path identifying the finite data with the data at the closed point. Paths to two lifts of the same marking differ by an element of $\Gamma$ trivial modulo $2^j$. This preserves the full quotient kernel by stability and acts trivially on each grade. The change $g_i$ therefore transports $e_i$ to the row $\bar e$ induced by $e$ on that grade, by the rule $e_i g_i^{-1}=e$. The corresponding assertion for the full row at higher precision is unnecessary.

Apply comparison once, replacing both flags at each selected embedding by the centre flags by stability and analytic dependence. On a grade the joint kernel in both copies has order at most $I^2$ by Smith form. Its logarithm is $o(\log K)$. The joint pushforward loses zero limiting size by \cite[Lemma 5.1]{M}, and it maps to the product of the separate images. Thus, denoting packets by parenthesized indices, \cite[(5.1)--(5.2)]{M} gives
\begin{align*}
 \sz X_{Q,(0)}
 &\le \sum_{i,J}\sz (e_i)_! X_{Q,(0),J}
 = \sum_{i,J}\sz (\bar e)_! X_{Q,(i),J}\\
 &\le \sum_i\sz(\bar e)_! X_{Q,(i)}
 =\sum_i\sz e_!X_{(i)} .
\end{align*}
Indeed grading an arrow produces arrows on the grades, so the sum after applying the graded maps is bounded above by the full image size. Finally $e$ on the original lattice maps to a line of weight zero with active index zero and dormant index $a$. Formula \eqref{formula} bounds its size by $2R+2a$.
\end{proof}

\section{A projector in a moving family}\label{moving}
\subsection{The differential test}
Write $V=R^n\pi_*\Q$ for a smooth projective family $\pi$ as in Theorem~\ref{param}, and $U=\End V$. Work in a local Betti marking about the point $x$ with rational extreme plane $L$. Cup product on $V$ is nondegenerate on $L$ since the pairing of a nonzero top form with its conjugate is nonzero. Let $P$ be the rational projection onto $L$ along $L^\perp$. At $x$ this is a Hodge endomorphism, acting by $1$ on $H^{n,0}$ and by $0$ on $H^{n-1,1}$, including when $n=2$.

Write $\theta_y:T_yS\to\operatorname{Hom}(H^{n,0}_y,H^{n-1,1}_y)$ for the infinitesimal variation on the top line. It is the differential of the top period map, by transversality. For any endomorphism $A$ of type $(0,0)$ at $y$, write $a$ for its scalar on $H^{n,0}_y$ and $A_1$ for its action on $H^{n-1,1}_y$.

\begin{lemma}\label{test}
For all $(y,A)$ sufficiently close to $(x,P)$ with $A$ of type $(0,0)$ at $y$, any holomorphic map $p:(Z,z)\to(S,y)$ on which the flat continuation of $A$ stays of type $(0,0)$ has $dp_z=0$.
\end{lemma}
\begin{proof}
The map $A_1-a\,\mathrm{id}$ is invertible by continuity, since at the centre it equals $-\mathrm{id}$. The injectivity of $\theta$ persists nearby. For each tangent vector $v$ at $z$,
\[
          (A_1-a\,\mathrm{id})\,\theta_y(dp_z v)=0.
\]
Indeed differentiate the eigenvector equation on a local generator of the pulled-back top line, using flatness of $A$, then reduce modulo the line. The derivative of the scalar contributes only a multiple of the generator. This proves the test. The nearby $A$ need be neither rational nor idempotent.
\end{proof}

\subsection{A normalized covector}
\begin{proof}[Proof of Theorem~\ref{param}]
Assume $x\notin S(k)$. Replace $S$ by a smooth affine open of the reduced $k$-Zariski closure of $x$ containing $x$. The point is generic over $k$ and the differential stays injective. Fix an affine coordinate $f$ with $f(x)$ transcendental. Let $\Lambda$ be the endomorphism lattice of the free integral middle cohomology. In the marking at $x$ choose an integer $m>0$ clearing denominators of $P$ and put
\[
 e(T)=m\tr(PT),\qquad e(1)=2m,\qquad r=\dim U .
\]
The trace pairing is perfect on this lattice. The identity is fixed even by arithmetic monodromy. The Hodge flag $G$ of the weight-zero system $U$ has $e(G_x^1)=0$.

Use the Betti-to-de Rham comparison $c$ on $U$. On the bundle of de Rham covectors $\ell$ with $\ell(1)=2m$, take the reduced $k$-closure of
\[
               w=(x,e\,c(x)^{-1}).
\]
Take a smooth affine open $W$ containing $w$, trivializing the needed bundles, and include the pullback of $f$ among its affine coordinates. This is a generic point over $k$ even if its coordinates have unexpected algebraic relations. No algebraicity of the de Rham projector has been assumed. On $W$ use the algebraic descending flag
\[
        \Act^0=U_{\Hd},\qquad \Act^1=\ker\ell,\qquad \Act^2=0,
\]
extended constantly on the two ends. It satisfies Griffiths transversality for the pulled-back connection since the target at step zero is the entire bundle. In Betti coordinates at $w$ the active flag $F=c^{-1}\Act$ has $F^1=\ker e$. This identity is required only at the centre.

Take simultaneously $(U,\Act)$ and $U(-n)$ with its Hodge flag. The latter is the twist of the dual of the row system $U^\vee$ required in \cite[Theorem 6.1]{M}, with indices in $[0,2n]$. Poincar\'e duality identifies $U$ with $V\otimes V(n)$, using the cup pairing in a fixed order. Thus all systems come from smooth projective cohomology, tensor operations and Tate lines, with horizontal maps and compatible Betti, algebraic de Rham and arithmetic dyadic realizations. Smooth proper comparison gives the arithmetic markings on free lattices, taking inverse limits and removing torsion. The extra de Rham flag needs no arithmetic marking. Use one fixed spreading for the collection, over a number field containing $\sqrt{-1}$.

\smallskip\noindent\emph{The moving quotient.}
Apply the moving construction of \S\ref{inputs} to $W,w,f$. Use grid ranges covering at least $[-2n,2n]$ and all auxiliary data. Suppose $q\ge2$ infinitely often. First pass to a subsequence with $q$ constant and $B_\R$ converging in the real Grassmannian to $B_\infty$, then apply Lemma~\ref{row} with $a=0$ to obtain $\sz X_Q\le 2Rq$. We explain the lower bound following \cite[Lemma 3.2]{ZY}.

The moving $B$ might approach a bad position relative to $G$. On $U_\C/(B_\infty)_\C$ take $D$ to be the image filtration of $G$. Since the kernel is real, weight-zero opposition gives $D^j+\overline{D^{1-j}}$ equal to the entire quotient. In particular
\[
       h(D)=\sum_{j=1}^{n}
        \big(\dim D^j+\dim D^{1-j}-q\big)\ge0.
\]
Choose a basis adapted to $D$ and lift each vector of index $p$ in $G^p$. For $j>-n$ let $G'^j$ be the span of the lifts of indices at least $j$, and put $G'^{-n}=U_\C$. Thus $G'\subset G$ stepwise. The lifts together with an orthonormal basis of $B_\C$ have uniformly bounded matrix and inverse by the limiting direct sum. This frame is adapted to $G'$ and $B$ and the induced indices on $Q$ are those of $D$. Weight zero makes moving and fixed norms equivalent. For $F$ take an orthonormal frame adapted to $B\subset\ker e$.

The identity gives an arrow from the state with $G'$ to that with $G$. Quotient preserves order. Apply the residue formula \cite[Theorem 5.2(4)]{M} only on the smaller state. The quotient of $F$ has $q-1$ indices equal to one and one equal to zero. Hence
\[
                 \sz X_Q\ge 2Rq+2\eta_0(q-1).
\]
This contradicts the upper bound for $q\ge2$.

\smallskip\noindent\emph{Fixed part.}
We have $q=1$ eventually, since $e\ne0$. For every $g\in\Gamma$ we have $eg=\lambda e$ over $\Q_2$. Evaluate on the identity endomorphism. Conjugation fixes it, so
\[
                    2m=\lambda\,2m,\qquad\lambda=1 .
\]
No division modulo two is involved. Restricting to geometric loops, comparison and injectivity of the integral lattice into its completion show that $e$ is invariant in the Betti marking on $Z_K(\C)$. Invariance of the trace pairing makes $P$ invariant too.

Choose $z_K$ on the lifted fine sheet and write $p_K:Z_K\to S$ for the composite and $y_K=p_K(z_K)$. In the pulled-back endomorphism variation, the global flat sections form a constant Hodge subvariation by the fixed part theorem \cite[Theorem 6.24]{FP}. This applies on a smooth algebraic base, without compactness. The middle cohomology has a polarizable integral variation using the relative ample class and Lefschetz decomposition, and the property passes to its endomorphisms.

Consequently the $(0,0)$ component $A_K$ of $P$ at $z_K$ extends to a flat section of type $(0,0)$ on $Z_K$. In the original local marking
\[
                  y_K\longrightarrow x,\qquad A_K\longrightarrow P
\]
by continuity of Hodge decomposition and the type of $P$ at $x$. In particular we can use the local test of Lemma~\ref{test} for all sufficiently large $K$. It forces $d(p_K)_{z_K}=0$. But $f\circ p_K$ is submersive there. This proves the general assertion on the base.
\end{proof}

There is no requirement that the geometric group act irreducibly, have positive rank or contain a transvection. The one-dimensional orbit case is the useful conclusion. Even if a larger Hodge locus passes through $x$, its tangent directions cannot preserve this particular endomorphism when the top line moves injectively. For a ramified or redundant parametrization, the differential test alone says nothing at a point of degeneracy. We next remove the choice of parametrization altogether.
\section{Intrinsic descent and moduli}\label{slice}
Let $K_X\simeq\mathcal O_X$, $h^{1,0}=0$, $n\ge2$. Embed $X$ by the complete linear system of a very ample power of its polarization $H$. Consider the open of the Hilbert scheme of smooth connected fibres and denote its point by $u$. The kernel of the embedded Kodaira--Spencer map
\[
        H^0(X,N_{X/\mathbf P^N})\longrightarrow H^1(X,T_X)
\]
is the tangent space to the $\mathrm{PGL}_{N+1}$ orbit. Indeed the normal sequence identifies the kernel with the image of the restricted ambient vector fields. The Euler sequence, completeness of the linear system and $H^1(X,\mathcal O_X)=0$ show that all restricted fields come from ambient fields.

\paragraph{A slice over $k$.}
In a $k$-affine chart embedded in affine space let $a$ be the orbit dimension. Choose $a$ affine linear forms over $\C$ vanishing at $u$ whose differentials restrict to a basis on the orbit tangent. The orbit is smooth. By the analytic implicit function theorem on the orbit, for every sufficiently small perturbation of the coefficients, including constants, there is a nearby orbit point satisfying all the equations, with the restriction still invertible. Choose the perturbed coefficients in the dense field $k$. For $a=0$ use $u$ itself.

Take the reduced $k$-closure of the resulting point $u'$ and pass to a smooth open containing it. Such an open exists by genericity in that closure. Its tangent meets the orbit tangent trivially because it lies in the common kernel of the perturbed differentials. No smoothness of the Hilbert scheme is needed. On this smooth base Kodaira--Spencer is injective at $u'$. Contraction with a volume form identifies $T_X$ with $\Omega_X^{n-1}$, so local Torelli gives injective top-line differential. The extreme plane is rational at $u'$ by isomorphism. Theorem~\ref{param} gives $u'\in\mathrm{Hilb}(k)$.

\paragraph{Recovering $H$.}
On this $k$-model the Picard scheme is locally of finite type with zero tangent space at every geometric point. Each complex point therefore comes from a $k$-point, represented by a line bundle since $k$ is algebraically closed. Apply this to the transported $H$ itself, preserving torsion information. Ampleness descends and finite presentation spreads the pair to a number field. This proves intrinsic descent, including the rigid case.

\paragraph{One embedding.}
For a fixed Hilbert polynomial take Viehweg's quasi-projective coarse moduli of polarized manifolds with semiample canonical bundle over $k$ \cite[Theorem 1.13]{V}. The two-variable polynomial $\chi(H^a\otimes K_X^b)$ here is just $\chi(H^a)$. Use the Calabi--Yau locus and fixed deformation problem as in \cite[Corollary 5.1]{I}. Triviality of the canonical bundle in the numerically trivial locus is detected by a nonzero section, and the Hodge numbers are locally constant in smooth proper families. One can also see base change from the geometric quotient construction of \cite{V}. This presentation persists over $\C$ by flat base change for invariant rings and the geometric orbit description. Choose a locally closed projective-space embedding over $k$ once. By the preceding argument every rank-two pair gives a $k$-point, so the finitely many coordinates are algebraic, independently of the choice of charge.

\section{One charge at a number-field fibre}\label{point}

In this section $T$ is a pure tensor construction in smooth projective cohomology at a number-field point, allowing Tate twists and the exterior powers used below. We take finite field extensions inside $\C$ when necessary. All cohomological comparisons use the same Betti marking.

\begin{lemma}[Stable subspaces]\label{line}
Let $B\subset T_B$ be rational and suppose $B_{\Q_2}$ is stable under an open subgroup of the arithmetic action. Then $B$ is a Hodge substructure.
\end{lemma}

\begin{proof}
We give the pure case of the shifted-line argument of \cite[\S15.2]{Z} using only \cite[Theorems 5.2 and 5.5]{M} for the comparison. Take the determinant line of $B$ in $\bigwedge^{\dim B}T$ and twist by the largest Hodge filtration index containing the line. This makes its induced filtration jump at zero. Write $Y$ for the twisted ambient exterior power, $d$ for its weight and $v$ for a primitive Betti generator of the twisted line. Its saturated dyadic lattice is stable after finite extension. The action on it is by a character $\chi$ into $\Z_2^\times$.

Take the Hodge comparison on $Y$ and the unit simultaneously. After the fixed spreading, enlarge the field so $\chi$ takes values in $1+4\Z_2$. Suppose it is nontrivial. Put $l=\lfloor\epsilon\log_2 K\rfloor$ with $0<2\epsilon<1/2$. For every large $K$ we can choose $g$ with $\operatorname{ord}_2(\chi(g)-1)=l$. Indeed successive squaring of any nontrivial value increases this valuation by one since $\operatorname{ord}_2(\chi(g)+1)=1$. Mark $v$ in the saturated line modulo $2^{2l}$. Its orbit has at most $2^{2l}$ elements. The reference and translated packets therefore satisfy \eqref{budget} for $\alpha=1/2$.

Compute the line residue first on a wide band in the Hodge state of $Y$. The flags are fixed, so fixed adapted frames suffice in pure weight. The residue has both indices zero and weight $d$. Put $b$ equal to the nearest integer to $(d/2)\log_2 K$. Cut out the $2l$ digits centred at $b$ in this residue, and the $2l$ digits centred at zero in the unit. Both markers are cold on the lower $l$ digits and hot on the upper $l$ up to a bounded number of endpoint digits. The coordinate map $1\mapsto v$ between the cut wires is an arrow by the product marker description. Indeed the identification is the ordinary identity in the two indicated bases after reindexing digits. Any discrepancy of one digit has vanishing normalized size and distance.

Test this arrow using the two sizes in \S\ref{inputs}. The full saturated line is stable without a marking. Its subgroup and quotient cuts are canonical, so only the map on $2l$ digits needs marking, independently of $b$. Comparison gives the arrow $1\mapsto\chi(g)v$ in the translated packet. At this same embedding the original $1\mapsto v$ is again an arrow by the marker calculation, since the complex fibre is unchanged. Subtract within that packet. On each copy the difference kills the wire subgroup of multiples of $2^l$ and induces an injection from its quotient to the corresponding subgroup of the target. This injects a hot object of size $2\epsilon$ into a cold one of size zero, impossible.

The twisted line is thus fixed over a finite extension. At a good place away from two the eigenvalue $1$ in $Y$ forces $d=0$ by Frobenius purity \cite{Weil}, which passes to tensor products, twists and exterior powers. A real vector in $F^0$ in weight zero is of type $(0,0)$. Untwisting makes the determinant a Hodge line. For $0<\dim B<\dim T$ its decomposable generator recovers $B$ as the kernel of wedging with it, so $B$ is stable under the Hodge torus. The other dimensions are immediate.
\end{proof}

\begin{proposition}[A linear period test]\label{linear}
Let $T$ have weight zero. Suppose $u\in T_{\Hd}(k)$ and a rational row $e$ kills $t=c_T^{-1}u$. Then $e$ kills the smallest rational Hodge substructure containing $t$ in its complexification.
\end{proposition}
\begin{proof}
We detail the step corresponding to the common-kernel argument of \cite[\S7]{M}. Assume $u,e\ne0$ and scale $e$ to be integral. Bound the absolute Hodge indices by $a$. Fix the exponents in \eqref{budget}, with $\alpha=1/2$, taking $\alpha_0<1/2$ for the point. Choose an integer $N$ with $\eta_0 N>a\dim T$. This is legitimate because $\eta_0$ is independent of the flag range. Use the active flag full through zero, the line $k u$ at indices $1,\ldots,N$ and zero above $N$. It is transverse at a point. In particular $e$ kills its first Betti step, while $G^{a+1}=0$. Include the Hodge comparison on $T(-a)$ in the same spreading.

After this spreading keep the ground field fixed. Use $B,Q,q$ from \S\ref{inputs} for the resulting fixed arithmetic image. The rational kernel $B$ is independent of scale, since it is uniquely specified by its dyadic extension. It is Hodge by Lemma~\ref{line}. The auxiliary field extension in that lemma concerns the fixed subspace and does not redefine the orbit span. If $t\notin B_\C$ the quotient has active index sum $N$ and dormant index sum zero by weight-zero symmetry. In this fixed situation the adapted frames for both flags exist with bounded norms. Lemma~\ref{row} and \eqref{formula} give
\[
         2Rq+2\eta_0 N\le\sz X_Q\le(2R+2a)q ,
\]
a contradiction. Thus $t\in B_\C$ and $B\subset\ker e$, as required.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{main}]
It remains to prove the implication from arithmeticity when $n\ge3$ is odd. Assume a number-field model. Let $X'$ be the complex conjugate variety, $V'=H^n(X',\Q)$, and let $j:V'\to V$ be induced by the antiholomorphic identification. Its \emph{complex-linear} extension interchanges Hodge indices. Take top de Rham generators over $k$ on both varieties. In Betti coordinates write $v,v'$ for their inverse comparisons and $w=jv'$. A nonzero rational charge is
\[
                  \gamma=A v+B w,\qquad AB\ne0
\]
by reality. On $T=(V\otimes V')(n)$ the pure tensor $v\otimes v'$ times the comparison factor of a Tate generator is the inverse comparison of an algebraic de Rham vector.

Trivialize the Betti Tate line rationally. The rational linear map
\[
       T_B\longrightarrow\bigwedge\nolimits^3 V,\qquad
       z\otimes z'\longmapsto\gamma\wedge z\wedge jz'
\]
kills this tensor. Apply Proposition~\ref{linear} to each coordinate row. The kernel contains a rational Hodge substructure containing the tensor after complexification. We do not assert that $j$ is a Hodge morphism.

Let $M$ be the joint Mumford--Tate group of $V\oplus V'$ with the Tate line adjoined, defined as the smallest rational algebraic group containing the image of the Hodge torus. It preserves that substructure because its stabilizer is rational and contains the torus. It is connected, since its identity component also contains the torus. Differentiate the resulting wedge identity for any element of $\Lie M_\C$ with components $(D,D')$ on the two factors. The Tate scalar multiplies a vanishing wedge. Substitution of $\gamma$ gives
\[
                    A Dv+B jD'v'\equiv 0\pmod{L_X}.
\]
Indeed wedging this combination with $v\wedge w$ gives the differentiated identity up to sign. The Lie algebra decomposes by Hodge type under the torus. For type $(-s,s)$ with $0<s<n$, the two terms belong respectively to $H^{n-s,s}$ and $H^{s,n-s}$. These are distinct since $n$ is odd. Both terms must vanish. Every remaining type sends $v$ into $L_X$ or to zero. Conjugating the conclusion shows that every Lie element also sends $w$ into $L_X$.

By connectedness the entire group preserves $L_X$. The span of the orbit of $\gamma$ is rational, as is seen by taking the coefficients of its coaction in $\Q[M]$. It is contained after complexification in $L_X$ and contains both extreme components by the Hodge torus action. This proves $r(X)=2$.
\end{proof}

\section{Scope}
Theorem~\ref{main} concerns the polarized pair. In a family over $k$ with classifying map to the indicated moduli scheme, the rank-two parameters form a union of fibres over a countable set of $k$-points. A rank-two parameter isolated in its own moduli fibre is therefore algebraic, including at a ramification point. A constant family illustrates why one cannot omit the qualification. Descent places no uniform bound on the number of such fibres or their degrees. Neither the rank-one argument nor the descent argument needs a full monodromy hypothesis.

\paragraph{Provenance.}
Christopher D. Long directed the research. OpenAI Codex assisted with the arguments, review, source checks and computations and generated most of the text. No part has been checked and understood by a human.


\begingroup\small
\begin{thebibliography}{99}

\bibitem{C} P. Candelas, X. de la Ossa, M. Elmi and D. van Straten,
\href{https://arxiv.org/abs/1912.06146}{A one parameter family of Calabi--Yau manifolds with attractor points of rank two}, arXiv:1912.06146 (2019).

\bibitem{Weil} P. Deligne,
\href{https://www.numdam.org/item/PMIHES_1974__43__273_0/}{La conjecture de Weil, I},
Publ. Math. IH\'ES \textbf{43} (1974), 273--307.

\bibitem{Go} D. Goel,
\href{https://hexagonmath.org/pdf/2612.01812v2}{Deligne's absolute Hodge conjecture holds for all smooth projective complex varieties}, Hexagon 2612.01812v2 (2026).

\bibitem{Lam} Y. H. J. Lam,
\href{https://arxiv.org/abs/2010.02063}{The attractor conjecture for Calabi--Yau variations of Hodge structures}, arXiv:2010.02063 (2020).

\bibitem{LT} Y. H. J. Lam and A. Tripathy,
\href{https://doi.org/10.1112/S0010437X24007036}{Attractors are not algebraic}, Compos. Math. \textbf{160} (2024), 1073--1100.

\bibitem{I} C. D. Long,
\href{https://hexagonmath.org/pdf/2612.01933v1}{Arithmeticity and transcendence of Calabi--Yau threefold attractors}, Hexagon 2612.01933v1 (2026).

\bibitem{LL} C. D. Long and A.-A. Le Blanc,
\href{https://hexagonmath.org/pdf/2612.01663v1}{A relative Grothendieck--Andr\'e period theorem for arbitrary mixed Nori motives}, Hexagon 2612.01663v1 (2026).

\bibitem{FP} J. S. Milne,
\href{https://www.jmilne.org/math/xnotes/svh.pdf}{Shimura varieties and moduli}, Theorem 6.24 (Griffiths--Schmid).

\bibitem{Mo} G. Moore,
\href{https://arxiv.org/abs/hep-th/9807087v3}{Arithmetic and attractors}, arXiv:hep-th/9807087v3 (2007).

\bibitem{Lect} G. W. Moore,
\href{https://arxiv.org/abs/hep-th/0401049v4}{Les Houches lectures on strings and arithmetic}, arXiv:hep-th/0401049v4 (2007).

\bibitem{A} OpenAI,
\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/Adelic-comparison-for-tensors-and-Hodge-filtrations-December-11-2026/build/main.tex}{Adelic comparison for tensors and Hodge filtrations}, December 11 edition (2026), revision \texttt{0364b3e06d1c}.

\bibitem{Z} OpenAI,
\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/Effective-Zilber-Pink-for-mixed-Shimura-varieties-December-11-2026/build/main.tex}{Effective Zilber--Pink for mixed Shimura varieties}, December 11 edition (2026), revision \texttt{0364b3e06d1c}.

\bibitem{M} OpenAI,
\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/Monodromy-and-algebraic-relations-among-periods-December-11-2026/build/main.tex}{Monodromy and algebraic relations among periods}, December 11 edition (2026), revision \texttt{0364b3e06d1c}.

\bibitem{V} E. Viehweg,
\href{https://page.mi.fu-berlin.de/esnault/books/vibuch.pdf}{Quasi-projective moduli for polarized manifolds}, Ergebnisse der Mathematik und ihrer Grenzgebiete (3), vol. 30, Springer, 1995.

\bibitem{ZY} Y. Zhang and Y. Yang,
\href{https://hexagonmath.org/pdf/2612.01726v1}{A conditional comparison of the Tate and Hodge conjectures}, Hexagon 2612.01726v1 (2026). PDF heading \emph{Period loci, Hodge classes and dyadic monodromy}.

\end{thebibliography}
\endgroup
\end{document}